\documentclass[11pt,letterpaper,abstract=true]{scrartcl}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[UKenglish]{babel}
\usepackage{csquotes}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tabularx}
\usepackage{etoolbox}
\usepackage{enumitem}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,
    pdftitle={Demand Bin Packing with Single-Exponential Dependence on the Accuracy Parameter},
    pdfauthor={Klaus Jansen and Felix Ohnesorge},
    pdfsubject={Approximation algorithms for Demand Bin Packing},
    pdfkeywords={demand bin packing, approximation algorithms, dynamic programming}
}
\numberwithin{equation}{section}

\setlist[enumerate]{itemsep=2pt,topsep=5pt}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Nzero}{\mathbb{N}_0}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\items}{\mathcal{I}}
\newcommand{\ILarge}{\mathcal{L}}
\newcommand{\IVer}{\mathcal{V}}
\newcommand{\IHor}{\mathcal{H}}
\newcommand{\ISmall}{\mathcal{S}}
\newcommand{\IMed}{\mathcal{M}}
\newcommand{\poly}{\mathrm{poly}}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\opt}{OPT}
\crefname{observation}{Observation}{Observations}
\Crefname{observation}{Observation}{Observations}
\definecolor{inkblue}{RGB}{32,87,123}
\newcommand{\doi}[1]{\mbox{\textsc{doi}\enspace\href{https://doi.org/#1}{\nolinkurl{#1}}}}

\title{\LARGE Demand Bin Packing with Single-Exponential\\
    Dependence on the Accuracy Parameter}
\author{%
    Klaus Jansen\thanks{Kiel University, \href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de},
    \url{https://orcid.org/0000-0001-8358-6796}}
    \and
    Felix Ohnesorge\thanks{Kiel University, \href{mailto:foh@informatik.uni-kiel.de}{foh@informatik.uni-kiel.de},
    \url{https://orcid.org/0009-0003-8023-3380}}
}
\date{}
\AfterEndEnvironment{abstract}{%
    \par\smallskip
    {\small\noindent\textbf{Keywords.} Demand bin packing, approximation algorithms, dynamic programming.\par
    \smallskip\noindent\textbf{Classification.} Theory of computation, approximation algorithms and scheduling algorithms.\par
    \smallskip\noindent\textbf{Funding.} Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project~number~453769249.\par}%
}

\begin{document}
\maketitle
\begin{abstract}
  In Demand Bin Packing, each item occupies an interval in a unit bin
  and uses a given amount of capacity throughout this interval.
  We give a deterministic algorithm that packs $n$ items into at most
  $(3/2+\eps)m$ bins whenever the optimum $m$ is at least four.
  For $m=1,2,3$ it uses at most $2,4,5$ bins, respectively.
  For $0<\eps\leq1/2$ and $k=1/\eps$ the algorithm uses
  $2^{O(k^5\log^4(2k))}n\log(n+1)$ arithmetic operations and
  comparisons. The main difficulty is to describe the capacity left
  in a bin by the items already packed. Our dynamic program records
  the total width at each remaining capacity and forgets the order
  in which these capacities occur. We show how to recover a packing
  from these totals and how to let many active items share a common
  time at which they release their capacity.
\end{abstract}

\section{Introduction}

How many machines do we need to complete a set of jobs by a common
deadline? Each job runs without interruption on one machine and uses
a fixed fraction of its capacity. Even two jobs of arbitrarily small
total work can require two machines. A job that runs for the entire
time window leaves no room for a job that needs the full capacity of
a machine, however short the second job may be. We study how the
number of machines we can guarantee depends on the time available
to compute an assignment.

Normalising the length of the time window and the machine capacity
to one gives \emph{Demand Bin Packing}. Each item $i$ in a collection
$\items$ has a width $w_i\in(0,1]$ and a height $h_i\in(0,1]$.
A packing assigns $i$ to a bin and chooses a start $s_i\in[0,1-w_i]$.
Write $e_i=s_i+w_i$. In each bin $B$ we require
\[
  \sum_{i\in B:\,s_i\leq x<e_i} h_i\leq 1
  \qquad\text{for all }x\in[0,1).
\]
There is no vertical coordinate. In particular, we can turn any
geometric packing of rectangles into a demand packing by retaining
their horizontal intervals. We use this observation to fill
containers and to pack the items left over by the algorithm.

We minimise the number of bins and write $m=\opt(\items)$ for the
optimum. For $F\subseteq\items$ put
$\area(F)=\sum_{i\in F}w_i h_i$. Integrating the load in each bin
gives $A=\area(\items)\leq m$. The algorithm uses $A$ and does
not need to know $m$. We assume $n=|\items|\geq1$. The empty
instance needs no bins.

\subsection{Approximation guarantee and running time}

Each item is listed individually. In the bit model, $N$ denotes the
total binary encoding length of the rational widths, heights and
accuracy parameter. Logarithms are to base two unless indicated
otherwise. We write $\N$ for the positive integers and
$\Nzero=\N\cup\{0\}$.

\begin{theorem}[Main result]\label{thm:single-exponential}
For $0<\eps\leq 1/2$ let $k=1/\eps$. There is a deterministic
algorithm for Demand Bin Packing that uses at most
\[
                     (3/2+\eps)m
\]
bins whenever $m\geq4$. For $m=1,2,3$ it uses at most $2,4,5$ bins,
respectively. The algorithm computes a bin and a start for each item in
\[
           2^{O(k^5\log^4(2k))}\,n\log(n+1)
\]
arithmetic operations and comparisons. On rational input its bit
complexity is $2^{O(k^5\log^4(2k))}\poly(N)$.
\end{theorem}

A single bound valid for every $m$ is $(3/2+\eps)m+1-2\eps$.
In particular, the absolute approximation ratio is at most two.
For $\eps>1/2$ we may run the algorithm with accuracy $1/2$.
The dependence on $1/\eps$ is single-exponential, that is, of the
form $2^{\poly(1/\eps)}$. For fixed $\eps$ the running time is
$O(n\log(n+1))$.

\subsection{Related work}

\paragraph{Demand Bin Packing.}
Albers, G\'alvez and \"Ozdemir~\cite{AlbersEtAl2025} gave an absolute
$3$-approximation. They obtained a tight $2$-approximation both for
squares and for instances in which all heights are at most $1/9$.
Even for squares, deciding whether one bin suffices is NP-hard.
Kar, Khan, Rau, Str\"omberg and Vesterlund~\cite{KarEtAl2026} obtained
the tight absolute ratio of two for arbitrary items. Their deterministic
algorithm uses at most $(3/2+\eps)m+4$ bins. Their randomised algorithm
achieves an asymptotic ratio of $1+\ln(3/2)+\eps$ with high probability.

Our starting point is the separation of items by a load profile in
each bin~\cite[Sections~2 and~3]{KarEtAl2026}. Kar et al.\ identify
the enumeration of these profiles as the source of the doubly
exponential dependence on $1/\eps$~\cite[Section~8]{KarEtAl2026}.
We show how to search over profiles with exponentially many steps
in single-exponential time. A separate treatment of small optima
removes the additive term for $m\geq4$.

\paragraph{Geometric bin packing.}
For two-dimensional bin packing without rotations, Harren et
al.~\cite{harrenEtAl2013} obtained an absolute $2$-approximation.
The requirement that each rectangle occupy a fixed vertical interval
can already change the answer for one bin. Albers et
al.~\cite[Figure~1]{AlbersEtAl2025} exhibit squares that fit in one
demand bin but admit no geometric packing in a unit square.
Kar et al.~\cite[Section~7]{KarEtAl2026} show that the two optima
agree on the hard instances of Bansal and Sviridenko~\cite{bansalSviridenko2004}.
Consequently, the lower bound of Chleb\'ik and Chleb\'ikov\'a~\cite{chlebik2009}
also rules out an asymptotic ratio below $1+1/2196$ for Demand Bin
Packing unless $\mathrm{P}=\mathrm{NP}$.

Jansen and Pr\"adel~\cite{JansenPradel2013} rounded one side of
each large rectangle to obtain an asymptotic $(3/2+\eps)$-approximation
for geometric bin packing. Bansal and Khan~\cite{BansalKhan2014}
combined this structure with the Round-and-Approx method of Bansal,
Caprara and Sviridenko~\cite{bcs2009} to obtain the asymptotic ratio
$1+\ln(3/2)+\eps$. We use linear grouping from one-dimensional bin
packing~\cite{FdlVL1981,KarmarkarKarp1982} to round the second side
and a shelf algorithm~\cite{CoffmanEtAl1980} to pack the remaining items.

\paragraph{Related scheduling problems.}
An instance fits in one demand bin precisely when its optimum peak
in Demand Strip Packing with deadline one is at most one.
G\'alvez et al.~\cite{galvez} and Deppert et al.~\cite{deppert}
independently obtained a ratio of $5/3+\eps$ for minimising the peak.
Eberle et al.~\cite{ehrw} improved the ratio to $3/2+\eps$.
In earlier work~\cite{joDemand} we attained this ratio in
$O(n\log(n+2))+2^{O(k\log^2(2k))}$ arithmetic operations and
comparisons. For integral widths, Jansen, Rau and Tutas~\cite{jrt}
obtained $5/4+\eps$ in pseudo-polynomial time. Even when one bin
suffices, an approximate peak may exceed one. In \cref{lem:partial}
we keep the capacity fixed and bound the area left unpacked.

Fixing the number of bins and minimising the common time horizon
gives Multiple Cluster Scheduling after scaling rational demands
to integral processor counts. Jansen and Rau~\cite{cluster} gave a
linear-time $2$-approximation and a simpler algorithm attaining
$9/4$ when the number of clusters is divisible by three.
Edler et al.~\cite{edler} extended the latter guarantee to every
number of clusters.

Prescribing the starts and minimising the number of bins gives
the uniform-capacity case of unsplittable flow on a path in rounds
(Round-UFP) studied by Kar, Khan and Wiese~\cite{roundUfp}.
The ordered endpoints define a path. Each item uses a subpath and
each bin supplies one copy of the path with unit edge capacities.

\subsection{Which information about a bin do we need?}

Suppose that a partial packing leaves half the capacity free for a
total time of $1/2$ and no capacity elsewhere. A further job of
width and height $1/2$ fits if the free time forms one interval.
It need not fit if that time is spread over several intervals.
This is the difficulty in replacing a load profile by the total
width at each of its heights. On the other hand, even two possible
heights on an exponentially fine grid give doubly exponentially
many profiles.

The factor $3/2$ comes from rounding one side of each large item.
After setting aside items of small total area, we obtain one main
bin and one auxiliary bin per optimal bin. Each auxiliary bin has
one of three shapes, and two of the same shape fit together in
one bin. In \cref{sec:rounded-witness} we show how to limit the
number of different sizes produced by this rounding.

In each resulting bin a step function separates the load of the
wide items from the capacity reserved for the narrow ones
(\cref{sec:profiles}). The number of steps can still be exponential
in $k$. Their order matters while we place the wide items. Once a
step has ended, we only need it for narrow items. We can therefore plan
the use of all steps of the same height together. When we recover
an actual profile, we cut this plan at the ends of its steps.
We bound the number of cuts and reserve enough space at each cut
to assign the narrow items whole. \Cref{fig:reconstruction}
illustrates why two different profiles can lead to the same state.

The other difficulty is to store the intervals that are still
active. Their right endpoints can lie between grid points, and
each such endpoint is expensive to specify. In \cref{sec:one-bin}
we first group intervals by start and then by end. By delaying
some releases of capacity we need to store only $O(k\log(2k))$
distinct off-grid times at once. Each takes $O(k^4\log^3(2k))$
bits to specify by its index. Their product gives the exponent
in \cref{thm:single-exponential}.

A second dynamic program chooses bins in blocks of a common size
determined by $A$ and the number of item types. This keeps the
number of sums we have to consider independent of $n$
(\cref{sec:combining}). The resulting packing uses at most
$(3/2+\eps/2)m+4$ bins. For $m\leq8/\eps$ we can afford to
try the large items individually at their exact sizes, with a
fixed accuracy for all other items. This avoids the extra bins
needed to round the large items. We give this construction in
\cref{sec:small-optima} and combine the bounds in
\cref{sec:guarantee}. The proof of the one-side rounding lemma
is in \cref{sec:structural-proof}.

\section{Rounding the input}
\label{sec:rounded-witness}

In the main run we take $u$ to be the least power of two at least
$4096/\eps$. In \cref{sec:small-optima} we use a constant value
of $u$ independent of $\eps$. For now it suffices that $u$ is a
power of two at least $16$. Put $\eta=1/u$ and
let $\lambda$ be the least power of two at least $\log_2(2u)$.
Thus $\lambda=\Theta(\log(2u))$ and $\lambda$ divides $u$.
Set
\[
    G=\frac{\eta^3}{\lambda},\qquad
    a=\frac{\eta^4}{\lambda},\qquad
    \delta_j=\eta^{8+7j}\quad (0\leq j<2u).
\]
The open intervals $(\eta^7\delta_j,\delta_j)$ are disjoint.
The sum, over the intervals, of the area of items with at least
one side in the interval is at most $2A$. Choose $\delta=\delta_j$
so that the corresponding items $\IMed$ have area at most $\eta A$.
Put $\mu=\eta^7\delta$ and set these items aside. We have
\begin{equation}
\label{eq:scales}
    \log(1/\mu)=O(u\lambda),\qquad
    \frac{\mu}{\delta a}=\eta^3\lambda\leq\eta,\qquad
    \frac aG=\eta,\qquad
    \frac1\mu,\ \frac a\mu,\ \frac G\mu\in\N.
\end{equation}
Classify the remaining items by the following table. All grids
below are constructed \emph{after} fixing these classes and $a$.
In particular $\delta<a<G$.

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Class & Width & Height & Quantity to be supplied\\
\midrule
Large $\ILarge$ & $w\geq\delta$ & $h\geq a$ & Number of compatible slots\\
Horizontal $\IHor$ & $w\geq\delta$ & $h<a$ & Height per rounded width\\
Vertical $\IVer$ & $w\leq\mu$ & $h\geq a$ & Width per rounded height\\
Small $\ISmall$ & $w\leq\mu$ & $h<a$ & Area\\
\bottomrule
\end{tabular}
\end{center}

We allow fractional items only in existence arguments. Horizontal
items may be divided in height and vertical items in width. Small
items may be divided in both dimensions. A lost fraction is charged
its own area. A slot or container of dimensions $(w,h)$ occupies
one interval of length $w$ with load $h$ throughout.

\subsection{Two rounding lemmas}

First we state the structural fact used to reduce the number of
large item types. Its proof is independent of the dynamic programs.
We refine the proof of the half-compliance theorem of
Kar et al.~\cite[Section 2.1]{KarEtAl2026} by counting designated
widths and heights separately.

\begin{lemma}[One-side rounding]
\label{lem:one-side}
Suppose items are packed in $m$ bins, $u\geq16$, and $\delta$
is one of the thresholds above. After omitting whole items of
total original area at most $13\eta m$, there is a packing in at
most $\lceil3m/2\rceil+1$ bins with the following property.
For every retained large item we can round up either its width
to one of at most $32u^3$ common widths or its height to one
of at most $8u\lambda$ common heights. Equality is allowed and
the increases are feasible simultaneously.
\end{lemma}

We prove \cref{lem:one-side} in \cref{sec:structural-proof}.
The values there may depend on an unknown packing. The next
lemma gives a computable grid that works for any small set of
thresholds.

\begin{lemma}[Weighted grid]
\label{lem:discretization-rounded-sizes}
Given $l$ numbers in $[0,1]$ with nonnegative weights of total
mass $M$, an integer $p\geq1$ and $0<\eta<1$, one can construct
a grid containing $0,1$ and at most $2p/\eta$ additional input
values in $O((l+1)\log(2p/\eta))$ operations.
For any set of at most $p$ thresholds, discard all entries in
open grid gaps containing a threshold. Their weight is at most
$\eta M$. For any remaining entry $d$ and threshold $s\geq d$,
the grid ceiling of $d$ is at most the grid floor of $s$.
\end{lemma}

\begin{proof}
If $M=0$, keeping just the endpoints suffices. Otherwise split
each open gap of mass greater than $\eta M/p$ at a weighted
median of its entries, leaving all copies of the median out of
both children. Each child has at most half the parent's mass.
After at most $\lceil\log_2(p/\eta)\rceil$ levels all gaps
meet the bound. There are fewer than $2p/\eta$ splits. At most
$p$ gaps are discarded, giving the weight bound. If $s$ lies
strictly between consecutive grid points $g,g'$, every surviving
$d\leq s$ is at most $g$. If $s$ is a grid point the conclusion
is immediate. Adding grid points only decreases gap masses.

We recall the linear-time selection argument of
Blum et al.~\cite{bfprt}.
Group the entries in fives, recursively select the median of
the medians of the full groups, and partition about this pivot,
handling ties together. At least $3l/10-O(1)$ entries are on
each weak side, so the two recursive calls have sizes at most
$\lfloor l/5\rfloor$ and $7l/10+O(1)$. Their sum is bounded by
a fixed fraction of $l$ for large $l$, proving linear time by
induction. For a weighted median, seek cumulative weight $M'/2$
in a gap of mass $M'$. Partition at an ordinary median and sum
the weights below and at it. Recurse on the appropriate strict
side, subtracting the skipped weight from the target when going
right, or return the pivot if its copies contain the target.
The number of entries at least halves at each recursion. Thus
each gap takes linear work and each level takes $O(l+1)$ work.
\end{proof}

\subsection{Enumerating the rounded types}

\begin{lemma}[Rounded item types]
\label{lem:rounded-witness}
We can enumerate $2^{O(u^4\lambda^2)}$ choices of slot pairs
$S_{\ILarge}$, horizontal widths $S_{\IHor}$ and vertical heights
$S_{\IVer}$, where
\[
   |S_{\ILarge}|=O(u^4\lambda),\qquad
   |S_{\IHor}|=O(u^2\lambda),\qquad |S_{\IVer}|=O(u^2\lambda).
\]
The large pairs use only $O(u^3\lambda^2)$ distinct widths.
For one choice there exists a packing in
$B=\lceil 3m/2\rceil+1$ bins after omitting items or fractions of
total original area $O(\eta m)$, including $\IMed$.
Every remaining large item fits a separate slot in both rounded
dimensions. The remaining horizontal and vertical pieces have the
rounded width and height, respectively, of their original item.
The rounding used to measure demand increases the area of every
item outside $\IMed$ by a factor of at most four, even if it was omitted.
\end{lemma}

\begin{proof}
\emph{Rounding in an unknown packing.}
Start with an optimum packing of $\items$ in $m$ bins, remove
$\IMed$ and apply \cref{lem:one-side} to the remaining packing.
This costs at most $13\eta m$ additional area. Pad the packing
with empty bins to obtain $B$ bins. Each surviving large item
now has a designated side rounded up to one of at most $32u^3$
widths or $8u\lambda$ heights. Restore the other classes to
their original sizes.

Group large items by the side rounded, its rounded value and a
dyadic band $(2^{-j-1},2^{-j}]$ of the other side. In a group of
$s\geq u$ items, sort the other side in decreasing order and form
blocks of $\lceil s/u\rceil$ items, with a possibly shorter last
block. Omit the first block. Round the other side in each later
block up to its maximum and move its items into distinct old slots
of the preceding block. Each item fits because the first side is
common and the second sides were sorted. The first block has at
most $2s/u$ items and the second sides differ by a factor of at
most two. Thus the loss is at most $4\eta$ times the group area
with the first side rounded. These areas sum to at most $B$.
For $s<u$ retain all sizes. Each group yields at most $u$
pairs. There are at most $16u\lambda$ width bands and
$6\lambda$ height bands, since $\log_2(1/\delta)\leq15u\lambda$
and $\log_2(1/a)\leq5\lambda$. For items rounded first in
width, each designated width contributes at most $6u\lambda$
pairs but just one width. For items rounded first in height,
each designated height contributes at most $16u^2\lambda$
pairs and as many possible widths. Thus the numbers of pairs
and distinct widths are bounded, respectively, by
\[
 \begin{aligned}
    32u^3\cdot 6u\lambda+8u\lambda\cdot16u^2\lambda
        &\leq 320u^4\lambda,\\
    32u^3+8u\lambda\cdot16u^2\lambda
        &\leq 160u^3\lambda^2.
 \end{aligned}
\]

For horizontal items group by dyadic width band, sort by decreasing
width and split each nonempty band into $u$ equal amounts of height.
Cut items at the boundaries as necessary. Omit the first part,
round each later part to its largest width and transfer it into the
previous part's intervals. Match equal amounts of height, splitting
pieces further if needed. Each piece inherits the old start of its
matched portion and fits in its width. For vertical items sort by
nonincreasing height within each height band and use equal amounts of width. A piece
then inherits a subinterval of its matched portion. In each band
the omitted area is at most $2\eta$ times the band area.
This gives $O(u^2\lambda)$ horizontal widths and $O(u\lambda)$
vertical heights since $\log(1/a)=O(\lambda)$. For an item split
between parts, all surviving pieces may use the smallest of their
rounded long sides, which still dominates the original long side.

\emph{Computable grids.}
Use the preceding counts for the two coordinates of large slots.
For the three classes apply \cref{lem:discretization-rounded-sizes}
with accuracy $\eta$ and respective threshold bounds
\[
   p_L=641u^4\lambda,\qquad
   p_H=17u^2\lambda,\qquad p_V=7u\lambda.
\]
These cover all scalar sizes just obtained, including both
coordinates of the large pairs and the endpoint $1$. Give each
relevant side the original area of its item as weight. For large
items include both sides in a common grid, so the total weight
is at most $2A$. The input to each grid
is the full class, independently of the unknown omissions. Include
$\delta,a$ and all dyadic endpoints from $\delta$ to $1$.
Adding endpoints can only decrease open-gap weights. The respective
grid sizes are
\[
      q_L=O(u^5\lambda),\qquad q_H=O(u^3\lambda),\qquad
      q_V=O(u^2\lambda).
\]
In particular $q_V\leq 50u^2\lambda$, including the extra
endpoints.

Project each unknown rounded size $s$ to the greatest grid point
at most $s$.
This projection cannot increase the number of distinct widths.
In the proof omit items having a relevant original side in an open
grid gap containing an unknown size. The grid lemma bounds the
additional area by $O(\eta A)$. Indeed, if a surviving side $d$
used a size $s$ in a gap $(g,g')$, then $d\leq s<g'$ implies
$d\leq g$. Thus rounding $d$ up on the grid fits the projected size.

Enumerate subsets of at most $320u^4\lambda$ slot pairs using
at most $160u^3\lambda^2$ distinct widths. Take them from the
$q_L^2$ grid pairs with width at least $\delta$ and height at
least $a$. Round each large input item up on the full large grid
in both coordinates. It may use any chosen slot dominating this
pair. For horizontal items enumerate subsets of at most $20u^2\lambda$
grid widths at least $\delta$, including the dyadic endpoints.
Round each original width up to the chosen subset. For vertical
items use the full vertical grid restricted to heights at least $a$
and round heights up on it. All upward roundings allow equality.

One guess includes all projected slots and horizontal widths.
Shrink the pieces and slots to the indicated sizes at their old
starts. This is feasible by the preceding gap argument. The dyadic
endpoints bound each upward rounding by a factor of two, also for
the omitted items. Small items are unchanged. Finally, the number
of guesses is at most
\[
     (1+q_L^2)^{O(u^4\lambda)}
     (1+q_H)^{O(u^2\lambda)}=2^{O(u^4\lambda^2)}.
\]
Only the analysis uses the omitted sets. The algorithm keeps every
item outside $\IMed$ available for assignment. For later use, the
omitted original area \emph{outside} $\IMed$ is at most
\[
     13\eta m+4\eta B+2\eta A+4\eta A\leq31\eta m.
\]
The four terms account for one-side rounding, large blocks,
fractional grouping and the three grids, respectively. Here
$B\leq3m$ for $m\geq1$.
\end{proof}

\section{Separation by a profile with few heights}
\label{sec:profiles}

A profile $P$ is a piecewise constant function $[0,1)\to[0,1]$ with
half-open steps. Write $\mathcal X_P$ for the set of left endpoints
of its steps, including zero, and $S_P$ for its set of values.
A separating profile bounds the large and horizontal load from
above and leaves height $1-P(x)$ for the vertical and small
items at every $x$.

\begin{lemma}[Reducing the number of heights]
\label{lem:rounding-profile-heights}
Given a separating profile $P$ in a fractional packing and an
integer $q\geq 1$, there exists a separating profile $P'\geq P$
with $\mathcal X_{P'}\subseteq\mathcal X_P$, $S_{P'}\subseteq S_P$
and $|S_{P'}|\leq q$, after removing at most $1/q$ rounded area
of vertical and small pieces and rearranging the rest of these
pieces. Large items and horizontal containers stay fixed.
\end{lemma}

\begin{proof}
Sort the steps of $P$ by nondecreasing height and partition them
into groups $G_1,\ldots,G_q$ of total width $1/q$ each, splitting
steps for this partition only. Let $p_j$ be the maximum height
in $G_j$ and put
\[
    P'(x)=\min\{p_j:1\leq j\leq q,\ p_j\geq P(x)\}.
\]
This is a function of $P(x)$ alone, so splitting a step creates
no new breakpoint of $P'$. For $x\in G_j$ we have
$P(x)\leq P'(x)\leq p_j$. Remove the vertical and small pieces in
$G_1$, of area at most $1/q$. For $j<q$ transfer the old vertical
and small load in $G_{j+1}$ into $G_j$ in order of cumulative width,
cutting at interval boundaries. This is feasible because
\[
      \max_{x\in G_j}P'(x)\leq p_j
      \leq\min_{x\in G_{j+1}}P(x).
\]
The lower load still fits since $P'\geq P$.
\end{proof}

\begin{lemma}[A separating profile on the grid]
\label{lem:structured-profile}
For the choice in \cref{lem:rounded-witness}, at an additional
loss of $O(\eta)$ rounded area per bin, horizontal pieces can be
replaced by containers of height $G$ of their own rounded widths.
Together with the large slots they admit a separating profile with
at most $u$ heights and at most
\[
     k_P=2\left\lceil\frac{1}{\delta a}\right\rceil+1
\]
steps, all starting in $\mu\Z$. Every profile height is a sum of
at most $K=1/a=u^4\lambda$ terms from
$\{G\}\cup\{h:(w,h)\in S_{\ILarge}\}$, allowing the empty sum.
\end{lemma}

\begin{proof}
Fix a bin and a rounded horizontal width $w$. Group starts into
cells $[jw,(j+1)w)$, $j\in\Nzero$. Within a cell sort by start
and partition the ordered height into full chunks of height $G$
and a remainder smaller than $G$. For each full chunk with a full
successor create a container of width $w$ and height $G$ at the
latest start of the chunk.

At $x$ the active starts belong to $(x-w,x]$. Within one cell they
form a prefix, a suffix, the whole cell or the empty set. In a
prefix or the whole cell charge each active container to its full
chunk. In a suffix charge it to its full successor, all of whose
starts are at least the latest start of the charged container's
own chunk. These charges are disjoint at each $x$, including at
tied starts. Thus the new load never exceeds the old load.
Less than $2G$ height is lost per cell. As starts are at most $1-w$,
at most $\lfloor 1/w\rfloor$ cells are nonempty. The total area
lost over all widths is bounded by
$2G|S_{\IHor}|=O(\eta)$. We may pool height of a common width
and assign it fractionally to the new containers.

Let $P_0$ be the load of the large slots and horizontal containers.
Each has area at least $\delta a$ and height at least $a$.
Consequently $P_0$ has at most $k_P$ steps and at most $K$ objects
are simultaneously active. On each cell $[j\mu,(j+1)\mu)$ replace
$P_0$ by its maximum there. The successive maxima are values of
$P_0$ at points in increasing order, so the step count cannot
increase. Only cells with a breakpoint in their interior can change.
Remove all vertical and small portions in those cells, of total
rounded area at most $\mu k_P=O(\eta)$ by \cref{eq:scales}.
Apply \cref{lem:rounding-profile-heights} with $q=u$. It loses at
most $\eta$ more area and preserves the grid and the set of
admissible heights. More explicitly, $|S_{\IHor}|\leq20u^2\lambda$
and $\mu k_P\leq3\eta$, so the three losses sum to at most
$40\eta+3\eta+\eta=44\eta$.
\end{proof}

\section{The one-bin dynamic program}
\label{sec:one-bin}

Fix a guess $S=(S_{\ILarge},S_{\IHor},S_{\IVer})$. A configuration
is a nonnegative integer vector indexed by the disjoint union
$T=S_{\ILarge}\sqcup S_{\IHor}\sqcup S_{\IVer}\sqcup\{*\}$.
The following table defines each coordinate and the area $a_i$
of one unit.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Index $i$ & One unit of supply & $a_i$\\
\midrule
Large pair $(w,h)$ & One slot of width $w$ and height $h$ & $wh$\\
Horizontal width $w$ & Height $\mu$ at width $w$ & $\mu w$\\
Vertical height $h$ & Width $\mu$ at height $h$ & $\mu h$\\
Small coordinate $*$ & Area $\mu$ & $\mu$\\
\bottomrule
\end{tabular}
\end{center}
A large item may use any slot that dominates its rounded pair.
For configurations $C'\leq C$ in the coordinatewise order put
\[
    \area_S(C-C')=\sum_{i\in T}a_i(C_i-C'_i).
\]
A \emph{raw} configuration measures supply in whole units before
reserving space for whole items. A \emph{credited} configuration
records the smaller supplies specified below. Unused capacity
may always be ignored.

\subsection{Sharing release times}

Call large slots and horizontal containers \emph{objects}. An
object is \emph{light} if its height is at most $\eta/4$.
Our sweep may keep an object active a little past its true end.
This lets many objects share one recorded end, called a
\emph{release time}. We first make room for these extensions.

\begin{lemma}[Slack for light objects]
\label{lem:light-slack}
In a bin with object load at most $P$, we can delete objects
of total slot and container area at most $3\eta$ so that
\begin{equation}
\label{eq:light-slack}
     \text{object load at }x\ \leq P(x)-\eta
     \quad\text{whenever a remaining light object covers }x.
\end{equation}
The profile and all vertical and small pieces stay fixed.
\end{lemma}

\begin{proof}
Let $f$ be the light load. Choose an inclusion-minimal subset
of the light objects whose load is at least $\min\{f(x),\eta\}$
everywhere. For every selected object $i$ there is a point
$x_i$ in its interval where its removal would violate this
condition, so the selected load there is less than $5\eta/4$.
At any $x$, the selected objects covering $x$ with $x_i\leq x$
all cover the largest of their witness points. Those with
$x_i>x$ all cover the smallest of theirs. Thus the selected
load is at most $5\eta/2$ everywhere, and integration bounds
its area. Delete the selected objects. Wherever a light object
remains we had $f(x)>\eta$, giving \cref{eq:light-slack}.
\end{proof}

\begin{lemma}[Shared release times]
\label{lem:releases}
Suppose the objects satisfy \cref{eq:light-slack} and their load
is at most $P$. Put $L=\log_2(4u)$ and $M=64uL$. We can delay
the ends of light objects to original ends or $\mu$-grid points
so that the extended load is at most $P$. At any
point, among all objects active after extension, at most $M$
distinct release times lie outside $\mu\Z$.
\end{lemma}

\begin{proof}
In this proof, original intervals are those just before delaying
the ends. Keep the ends of nonlight objects and all grid ends
unchanged. In each $\mu$-grid cell $I=[l,b)$, consider the light
objects with ends strictly inside $I$. All started before $l$
since their widths are at least $\delta>\mu$. Their total height
is therefore at most one.

Skip empty lists. Order each remaining list by start, breaking
ties arbitrarily. For
each object let $v$ be the total height preceding it in this
order and put $\rho=\eta/4$. Form an initial group with
$v<\rho$, followed by groups indexed by $0\leq j<L$ with
\[
             2^j\rho\leq v<2^{j+1}\rho .
\]
Since $2^L\rho=1$ these groups exhaust the list. The initial
group has height at most $2\rho$. Delay its ends to $b$ if
some original light interval covers the whole cell. Otherwise
delay them to the latest of \emph{all} the light ends strictly
inside $I$.

Within group $j$ order the objects by end. Divide them into
blocks by the integer part of their preceding height in this
new order divided by $\tau=\eta/(2L)$. Delay each end to its
block's last end. The height of a block excluding its last
object is less than $\tau$, even if that last object is tall
relative to $\tau$. A block adds load only from its first end
up to, but excluding, its last end. These intervals are disjoint
within group $j$, so the group adds at most $\tau$ load at any
point, as illustrated in \cref{fig:releases}. Together the groups add
at most $2\rho+L\tau=\eta$ within the cell. Wherever they add
load, an original light interval was active, either one spanning
the cell or one ending at the chosen later end. Hence the
extensions respect $P$ by \cref{eq:light-slack}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.61cm,y=0.43cm,font=\small,
    old/.style={draw=inkblue,line width=1.5pt},
    extra/.style={draw=orange!75!black,line width=1.5pt},
    guide/.style={draw=black!45,densely dashed,thin}]
  \draw[guide] (0,0) -- (0,6.6) (10,0) -- (10,6.6);
  \draw[guide] (4,3.55) -- (4,6.55) (9,0.55) -- (9,3.45);
  \foreach \row/\finish/\release in {6/1/4,5/2.5/4,4/4/4,3/5.5/9,2/7/9,1/9/9}{
    \draw[old] (-0.5,\row) -- (\finish,\row);
    \draw[extra] (\finish,\row) -- (\release,\row);
    \fill[inkblue] (\finish,\row) circle[radius=1.65pt];
  }
  \draw (0,0) -- (10,0);
  \node[below] at (0,0) {$l$};
  \node[below] at (10,0) {$b$};
  \node[below] at (5,0) {Delayed releases};
  \begin{scope}[xshift=8.05cm]
    \draw[guide] (0,6) -- (10,6) (10,6.6) -- (10,0);
    \draw[guide] (0,2) -- (1,2) (0,4) -- (2.5,4);
    \fill[orange!20] (1,0) -- (1,2) -- (2.5,2) -- (2.5,4) -- (4,4)
      -- (4,0) -- (5.5,0) -- (5.5,2) -- (7,2) -- (7,4) -- (9,4) -- (9,0) -- cycle;
    \draw[extra] (0,0) -- (1,0) -- (1,2) -- (2.5,2) -- (2.5,4) -- (4,4)
      -- (4,0) -- (5.5,0) -- (5.5,2) -- (7,2) -- (7,4) -- (9,4) -- (9,0) -- (10,0);
    \draw (0,6.6) -- (0,0) -- (10,0);
    \foreach \row/\amount in {2/{\tau/3},4/{2\tau/3},6/{\tau}}
      \node[left] at (0,\row) {$\amount$};
    \node[below] at (0,0) {$l$};
    \node[below] at (10,0) {$b$};
    \node[below] at (5,0) {Additional load};
  \end{scope}
\end{tikzpicture}
\caption{Six objects of height $\tau/3$ in one group, ordered by
their ends in the cell $[l,b)$. The dots mark the true ends.
Extending each block of three to its last end adds the orange
portions on the left. The two blocks contribute additional load
on disjoint intervals, as shown on the right.}
\label{fig:releases}
\end{figure}

It remains to count the release times visible at a sweep point
$x$. Grouping by start is essential here, since many objects
ending in a future cell may not have started yet. For each cell
strictly after the cell of $x$, let $H_I$ be the height of its
listed objects already started at $x$. For the cell of $x$ use
the entire list height instead. The future lists so counted are
disjoint subsets of the original objects active at $x$, whence
$\sum_I H_I\leq2$.

If group $j$ contributes an active object, then $2^j\rho\leq H_I$.
Its full height is at most $2^{j+1}\rho$, so it uses at most
$1+2^{j+1}\rho/\tau$ blocks. Summing this geometric bound gives
\[
  \sum_{j:\,2^j\rho\leq H_I}
       (1+2^{j+1}\rho/\tau)
       \leq 2H_I/\rho+4H_I/\tau .
\]
The initial groups contribute at most two further off-grid
times in total. Indeed, only the current cell and the last
future cell with $H_I>0$ can contribute one. Any earlier
future cell is spanned by an already started light object
ending in that last cell. Finally, at most $4u$ nonlight
objects are active. Since $\sum_I H_I\leq2$, the total number of
distinct off-grid times is at most $4/\rho+8/\tau+2+4u\leq M$.
\end{proof}

\subsection{Constructing the catalogue}

\begin{lemma}[A catalogue for one bin]
\label{lem:configuration-dp}
In $2^{O(u^5\lambda^4)}$ arithmetic operations and comparisons
one can construct a catalogue of credited configurations, each
with a corresponding layout. Suppose a raw configuration $C$ can be
supplied by large slots, horizontal containers of height $G$,
and fractional vertical and small items separated by a profile
as in \cref{lem:structured-profile}, with the additional slack
of \cref{eq:light-slack}. Then some catalogue entry
dominates a $C'\leq C$ with the same large counts and
\[
    \area_S(C-C')\leq
    \eta+2a+\mu(k_P+2D+1)=O(\eta),\qquad
    D=u+|S_{\IVer}|.
\]
For a given $C$ we can therefore return a feasible layout with
these credits or certify that no witness meets the hypotheses.
Only the witness needs to satisfy \cref{eq:light-slack}.
\end{lemma}

\begin{proof}
We first restrict the possible interval endpoints. We then sweep
these endpoints and reconstruct the unused capacity from each
terminal state.

\paragraph{Candidate endpoints.}
Let $W$ contain the widths of large slots and horizontal containers.
Enumerate and sort the distinct elements of
\[
 \mathcal X=
 \left\{j\mu+\sum_{w\in W}b_w w\ \middle|\
    j,b_w\in\Nzero,\ j\leq 1/\mu,\ b_w\leq 1/\delta
 \right\}\cap[0,1].
\]
This set includes zero, one and every possible profile breakpoint.
We show that the large slots and horizontal containers can use
endpoints in $\mathcal X$ while respecting a fixed profile $P$.
Place a fixed auxiliary interval of height $1-p$ on each step of
height $p$. For each pair of originally disjoint intervals preserve
the constraint that the earlier one ends before or at the start of
the later one. In increasing order of old starts, move each movable
interval to the maximum of zero and the new ends of its predecessors.
Fixed intervals retain their positions. By induction no start
increases. In particular every constraint into a fixed interval
also holds.

Any family simultaneously active after this operation was pairwise
intersecting before it. For finitely many half-open intervals this
implies a common point, since the latest start is strictly before
the earliest end. Thus the load remains feasible, including the
fixed intervals, and the movable load stays below $P$. Tracing a
tight predecessor chain back to zero or a fixed endpoint gives
a grid offset plus widths of total length at most one. Every
movable width is at least $\delta$, proving the endpoint claim.

The same argument preserves \cref{eq:light-slack}. If a light
object is active, take the common point of the old intervals
including the fixed interval for the current step. The old load
there had the required slack under that same profile height.
Apply \cref{lem:releases} to the resulting packing. All release
times belong to $\mathcal X$, and no more than $M$ distinct
off-grid times are active together.

\paragraph{States and transitions.}
Enumerate the sums allowed by \cref{lem:structured-profile} that
are at most one and guess a subset $S_P$ of at most $u$ such levels.
Sweep $\mathcal X$ in increasing order. For this guess a state
stores
\begin{enumerate}
    \item the multiset of active pairs (release time, height),
    \item the large counts and the number of horizontal containers
          of each width started so far,
    \item the current level, the number of steps begun, and for
          each $p\in S_P$ the number of $\mu$-cells assigned level $p$.
\end{enumerate}
Initially all counts are zero, the multiset is empty and the level
is undefined. At $x$ first expire all objects with release time $x$.
If $x<1$ is a grid point, select the level for the whole cell
$[x,x+\mu)$, increment its cell count and start a step at zero or
on a change of level. Elsewhere the level is unchanged. Reject
more than $k_P$ steps. At each $x<1$ try every multiset of at most
$K$ new large slots and horizontal containers, including the empty
choice. For each new object of width $w$, require $x+w\in\mathcal X$
and choose a release time in $\mathcal X$ at least $x+w$.
Reject if the combined load exceeds the selected level or if
the combined multiset contains more than $M$ distinct off-grid
release times. Insert the new pairs and count each object
once, at its start.
At $1$ only expire objects and require the active multiset to be
empty.

All load tests hold throughout the intervals between events.
In the output use the true widths at the recorded starts.
Shortening each interval back to its true end can only reduce
the load. Thus a state need not retain any of the true ends.
Equal states have exactly the same choices for the rest of the
sweep. Keep one predecessor and its choices per state. In particular,
if $n_w$ horizontal containers have started, their credited total
height is $n_w(G-a)$, an integer multiple of $\mu$ by
\cref{eq:scales}. The difference
from raw horizontal supply has area at most
\[
      \sum_w w n_w a
        =\frac aG\sum_w w n_w G\leq\eta.
\]

\paragraph{Recovering vertical and small capacity.}
At a terminal state let $W_p$ be $\mu$ times the cell count at
level $p$. A pattern at level $p$ is a vector
$c\in\Nzero^{S_{\IVer}}$ of multiplicities satisfying
$\sum_h h c_h\leq 1-p$. Write $\mathcal P_p$ for all such
patterns, including zero, and $z_{p,c}=1-p-\sum_h h c_h$.

Fix a witness for the raw configuration and follow its sweep to
a terminal state. The saved predecessor chain for this state may
describe a different profile, but its widths $W_p$ agree with
those of the witness. Let $v_h$ be the total width of vertical
pieces of height $h$ in the witness. Slice the witness at all
vertical endpoints and profile breakpoints. The resulting pattern
widths give a nonnegative solution of
\begin{align}
  \sum_{c\in\mathcal P_p} y_{p,c} &= W_p
       &&(p\in S_P),\label{eq:profile-widths}\\
  \sum_{p\in S_P}\sum_{c\in\mathcal P_p} c_h y_{p,c} &= v_h
       &&(h\in S_{\IVer}).\label{eq:vertical-widths}
\end{align}
Every solution leaves the same area for small items, namely
\[
  \sum_{p,c} z_{p,c}y_{p,c}
      =\sum_p(1-p)W_p-\sum_h h v_h.
\]
This covers the witness's small demand.

We use a simple support bound twice in this paper. In any feasible
finite system of linear equations with nonnegative variables, take
a solution with the fewest positive entries. Their columns are
linearly independent. Indeed, given a dependence supported there,
choose its sign to have some positive coefficient. Subtract the
largest multiple of the dependence that preserves nonnegativity,
namely the minimum ratio of a current entry to its positive
coefficient. The equations still hold and at least one entry
vanishes, a contradiction. Thus the number of positive variables
is at most the number of equations.

Applied to \cref{eq:profile-widths,eq:vertical-widths}, this gives
at most $|S_P|+|S_{\IVer}|\leq D$ positive widths. Round each positive
width down to a multiple of $\mu$, leaving unused space empty.
The joint loss in vertical and small area is at most $\mu D$,
as the sum of the heights using any one width is at most one.

The algorithm does not know $v_h$. It enumerates lists of at most
$D$ triples $(p,c,d)$ with $c\in\mathcal P_p$ and
$d\in\mu\N\cap(0,1]$, checking that the widths at each level sum
to at most $W_p$. This includes the rounded sparse solution.
For each level concatenate its triples and distribute them, in
order, over the reconstructed steps of that level, cutting only
when a step ends. All cuts are at grid points. Each step boundary
causes at most one extra piece, so there are at most $D+k_P$
columns in total. This works for \emph{every} retained profile
with these totals and the step bound, even if its steps occur in
a different order. \Cref{fig:reconstruction} illustrates the cut.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.76cm,y=0.59cm,font=\small,
  slot/.style={draw=inkblue,fill=inkblue!17},
  xp/.style={draw=teal!80!black,fill=teal!21},
  yp/.style={draw=orange!70!black,fill=orange!28}]
  \foreach \offset in {0,10}{
    \begin{scope}[xshift=\offset*0.76cm]
      \draw[slot] (0,0) rectangle (8,1);
      \draw[black!60] (0,0) rectangle (8,4);
      \foreach \pos/\value in {1/{1/4},3/{3/4},4/1}
        \node[left,inner sep=3pt] at (0,\pos) {$\value$};
      \foreach \k in {0,...,8} \draw (\k,0) -- +(0,-0.11);
      \node[below] at (0,-0.1) {$0$};
      \node[below] at (8,-0.1) {$1$};
    \end{scope}
  }
  \foreach \i in {3,5,6,7,11,12,16,17}
    \draw[slot] (\i,1) rectangle +(1,2);
  \draw[xp] (0,1) rectangle (3,3) node[midway] {$X$};
  \draw[yp] (4,1) rectangle (5,2) node[midway] {$Y$};
  \draw[xp] (10,1) rectangle (11,3) node[midway] {$X$};
  \draw[xp] (13,1) rectangle (15,3) node[midway] {$X$};
  \draw[yp] (15,1) rectangle (16,2) node[midway] {$Y$};
  \node[below] at (4,-0.1) {Original profile};
  \node[below] at (14,-0.1) {Retained profile};
\end{tikzpicture}
\caption{Both placements of the five blue slots give four steps,
end at height $3/4$ and have $W_{1/4}=W_{3/4}=1/2$. The sweep
retains only one of the two layouts. At level $1/4$ we need
width $3/8$ for pattern $X$ and $1/8$ for $Y$. On the right
we divide $X$ into widths $1/8$ and $2/8$ before assigning
whole items.}
\label{fig:reconstruction}
\end{figure}

In a resulting column of width $d$ and pattern $c$, place $c_h$
vertical containers of height $h$ for each $h$, and one small
container of height $z=a\lfloor z_{p,c}/a\rfloor$. All use the
same interval of width $d$. For $s_+=\max\{s,0\}$ credit each
vertical container with width $(d-\mu)_+$ and the small container
with area $(d-\mu)_+(z-a)_+$. Omit zero-credit containers.
The loss in this column, including height rounding and the reserves,
is at most
\[
    \mu\Bigl(\sum_h h c_h+z\Bigr)+2ad\leq\mu+2ad.
\]
The column widths sum to at most one. Round the \emph{sum} of
small credits down to a multiple of $\mu$ once per bin, losing
less than $\mu$. Thus the total additional loss for vertical
and small items is at most $\mu D+\mu(D+k_P)+2a+\mu$.
This bound uses the number of actual steps, independently of
$|\mathcal X|$.

Record each resulting credited configuration and a pointer to
its layout. One layout per equal vector suffices. For the witness,
the endpoint argument and the sweep preserve a terminal state
with its slot counts, horizontal counts and level widths. The
list just proved to exist supplies a vector $c^*$ whose coordinatewise
minimum with $C$ gives the asserted $C'$. Taking this minimum
only ignores excess supply. A scan of the catalogue therefore
also gives the claimed test for $C$.

\paragraph{Running time.}
All logarithms in the following counts are to base two. Put
$t=|S_{\ILarge}|+|S_{\IHor}|+|S_{\IVer}|+1=O(u^4\lambda)$.
By \cref{lem:rounded-witness}, $|W|=O(u^3\lambda^2)$ even
including the horizontal widths. The number of coefficient
tuples generating $\mathcal X$ is at most
\[
    (1+1/\mu)(1+1/\delta)^{|W|}=2^{O(u^4\lambda^3)}.
\]
There are at most $(t+2)^K$ candidate levels, and guessing up to
$u$ of them takes $2^{O(uK\log(t+2))}=2^{O(u^5\lambda^2)}$
choices.

For a fixed guess, store a sorted list of the at most $M$
distinct active off-grid release times as indices into
$\mathcal X$. Each of the at most $K$ active objects records
a height index and either a grid index or a reference to the
list. Thus the active multiset takes
\[
  O\bigl(M\log(|\mathcal X|+1)
      +K\log((t+2)(1+1/\mu+M))\bigr)
     =O(u^5\lambda^4)
\]
bits, since $M=O(u\lambda)$ and $K=u^4\lambda$.
To enumerate transitions, first guess a list of at most $M$
off-grid times for the batch, then choose each new object's
type and release time using the same encoding. Merge the two
lists and reject a union larger than $M$. This also bounds the
logarithm of the number of batches by $O(u^5\lambda^4)$.

Each count or credited coordinate is at most $1/(\mu\delta)$
by area and the minimum dimensions. The type counters therefore
use $O(tu\lambda)=O(u^5\lambda^2)$ bits. The profile counters take
$O(u\log(1+1/\mu)+\log(k_P+1)+\log(u+1))$ bits, encoding the
current level by its index in $S_P$.

For a fixed level each component of a pattern is at most $K$,
so there are at most $(K+1)^{|S_{\IVer}|}$ patterns. The logarithm
of the number of lists tried per terminal state is at most
\[
 O\left(D\left(\log(u+1)+|S_{\IVer}|\log(K+1)
                  +\log(1+1/\mu)\right)\right)=O(u^4\lambda^3).
\]
One reconstructed path and its columns take at most
$2^{O(u^4\lambda^3)}$ operations to process. Multiplying the
bounds for guesses, events, states, transitions and terminal
lists, including sorting to merge equal states, gives the stated
time. In particular we never enumerate sequences of choices of
length $|\mathcal X|$.
\end{proof}

\section{Combining bins and assigning whole items}
\label{sec:combining}

\subsection{Packing the remaining items on shelves}

We recall the shelf-packing bounds of
\cite[Lemmas 2.32 and 2.34]{KarEtAl2026} and include the short
argument to make the running time and additive term explicit.

\begin{observation}[Shelf packing]
\label{obs:shelves}
Next Fit Decreasing Height (NFDH) in a rectangle of dimensions
$(d,z)$ either packs all items of widths at most $w\leq d$ and
heights at most $h\leq z$, or packs area at least $(d-w)(z-h)$.
An arbitrary set of items of area $R$ can be packed in at most
$\lfloor4R\rfloor+2$ unit bins. Both routines take linear time
after sorting by height.
\end{observation}

\begin{proof}
Process items by nonincreasing height, filling each shelf from
left to right. Its height is that of its first item. If the next
item fails to fit horizontally, start a new shelf above it.
Suppose the first $\ell$ shelves fit and the next one would exceed
the rectangle height. Let $s_1,\ldots,s_{\ell+1}$ be the heights of
the items starting these shelves, including the first rejected
item. Shelf $j\leq \ell$ uses width at least $d-w$ at heights at
least $s_{j+1}$. Since $\sum_{j=2}^{\ell+1}s_j>z-s_1\geq z-h$,
the area bound follows.

For unit bins, give each item with both sides greater than $1/2$
its own bin. Stack the other items of width greater than $1/2$
by next fit. Each closed bin has occupied height greater than
$1/2$ and hence area greater than $1/4$. Among items of width at
most $1/2$, place those taller than $1/2$ side by side by next
fit, again obtaining area greater than $1/4$ in each closed bin.
If their last bin uses width $x$, start NFDH for the remaining
items in its free rectangle, then continue in fresh bins. Take
$x=0$ if there are no tall items. If the mixed bin closes, its
area is at least $x/2+(1/2-x)_+/2\geq 1/4$ by the shelf bound
when $x\leq 1/2$, and by the tall items alone otherwise.
Each further closed bin has area at least $1/4$. Only the last
bin of each of the two width classes can be underfilled.
\end{proof}

\subsection{Selecting bins in blocks}

For each guess let $\mathcal D\subseteq\Nzero^t$ be the catalogue
of \cref{lem:configuration-dp}. All its coordinates measure
credited supply. To avoid a dependence of the exponent of $n$ on
$t$, we select bins in blocks of equal size. This also allows the
large-item assignment to be postponed until the slot multiplicities
are known.

\begin{lemma}[Choosing bins in blocks]
\label{lem:block-selection}
Set $b=\max\{1,\lfloor A/(u(t+1))\rfloor\}$ and $J=20u(t+1)$.
A second dynamic program produces a collection of candidates
such that for every multiset of $B=\lceil 3m/2\rceil+1$ catalogue
entries, some candidate dominates its total supply and uses at
most $B+\eta A$ bins. The number of candidates and the number
of operations to construct their compressed representations are
$2^{O(u^5\lambda^2)}$, apart from computing $A$ and $b$.
\end{lemma}

\begin{proof}
Start with $V_0=\{0\}$ and compute
\[
      V_{j+1}=\{v+c:v\in V_j,\ c\in\mathcal D\}
      \qquad(0\leq j<J).
\]
Keep a predecessor per distinct sum in each layer. A vector
$v\in V_j$ represents $jb$ bins of total supply $bv$. Use all
layers, including layer zero.

By \cref{obs:shelves}, $m\leq 4A+2$ and hence
$B\leq 6A+5$. If $b=1$, then $A<2u(t+1)$, so $B\leq J$ and the
multiset's total supply occurs in layer $B$. If $b\geq2$, append
a coordinate equal to one to each catalogue vector. Their prescribed sum, with
last coordinate $B$, is a nonnegative combination of these
augmented vectors. The support argument in the proof of
\cref{lem:configuration-dp} uses at most $t+1$ of them. Thus the
exact total supply is $\sum_i\alpha_i c_i$ with at most $t+1$
positive coefficients and $\sum_i\alpha_i=B$. Use
$\lceil\alpha_i/b\rceil$ blocks of entry $c_i$. Nonnegativity
gives domination, and the number of
extra bins is at most $(t+1)b\leq\eta A$. Since
$b\geq A/(2u(t+1))$, the number of blocks is at most
\[
     B/b+t+1\leq 12u(t+1)+5/b+t+1\leq J.
\]
Thus the required sum occurs, regardless of which predecessor was
retained. The sparse representation is needed only for this proof.

The stored vectors are the unscaled sums $v$. Each coordinate is
at most $J/(\mu\delta)$, so each vector takes
$O(tu\lambda)=O(u^5\lambda^2)$ bits. The same bound applies to
one catalogue vector. Enumerating all sums, sorting and merging
them in each of the $J$ layers proves the claim.
\end{proof}

\subsection{Filling a candidate}
If its bin count is at least $n$, the trivial packing is at least
as good. Otherwise reconstruct its layouts. Bin indices and
locations of unused slots or containers of a given type can be
kept in lists. We assign the items as follows.

\begin{itemize}
\item \emph{Large items.} Group the items by their full grid pairs
$(w,h)$. Construct a network with one node per such type and one
per chosen slot type. Source arcs have capacity equal to the item
counts. Add arcs from an item type to every slot type dominating
it in both coordinates, and from slot types to the sink with the
available multiplicities. An item type may also send flow directly
to the sink at cost $wh$ per unit. All other arcs have zero cost
and capacities can be capped at $n$. Send as many units as there
are large items. An integral minimum-cost flow minimises the total
rounded area left unmatched. Assign the matched items to individual
slots at their starts. The network has size polynomial in $u$.

For completeness, start with zero flow and augment by one unit
at a time. Use each arc's unused capacity forward and its current
flow backward, with negated cost on backward arcs. A minimum-cost
integral flow of its current value has no negative-cost cycle in
this residual network, since sending one unit around such a cycle
would improve it. Initially the network is acyclic. While more
flow is needed, a residual source-to-sink path exists, even using
only an unsaturated item arc and its rejection arc. Choose a
shortest path. To see optimality, compare with any integral flow
of value one larger. Its difference from the current flow is a
residual path plus cycles. Indeed, add one arc from sink to source
to balance the difference, then repeatedly follow and remove
cycles of positive integral multiplicity. Removing the added arc
from its cycle gives the path. Since the other cycles have
nonnegative cost, the chosen augmentation is optimal by induction.
A shortest simple path uses at most the number of vertices minus
one arcs. Starting with distance zero at the source and infinity
elsewhere, compute minimum costs with at most $j$ arcs from those
with at most $j-1$ by trying every possible last arc and retaining
old minima. This takes $\poly(u)$ operations per augmentation,
and there are at most $n$ augmentations.

\item \emph{Horizontal and vertical items.} For each horizontal
width stack whole items at the container start. When the next
item fails to fit, try it in the next container. Each closed
container then holds more than $G-a$ height. Similarly place
vertical items of one height side by side. A closed container of
width $d$ holds at least $(d-\mu)_+$ width. These guarantees
apply whenever items of that type remain.

\item \emph{Small items.} Use NFDH in the small containers,
continuing with the first unplaced item
when opening the next container. Every positive-credit container
has width at least $\mu$ and height at least $a$. By
\cref{obs:shelves}, a container of dimensions $(d,z)$
either takes all remaining items or receives area at least
$(d-\mu)_+(z-a)_+$. The geometric shelf packing inside a container
respects its load bound.
\end{itemize}

Consequently, if $D_w$ is the total horizontal height demanded at
width $w$ and $F_w$ the credited height supplied there, the
unplaced rounded area is at most $w(D_w-F_w)_+$. For vertical
height $h$ the corresponding bound is $h(D_h-F_h)_+$ in terms of
widths, and for small items it is the positive part of the area
deficit. These bounds hold for any representative with the same
total credits. The optimal unmatched large area can only decrease
when slot counts increase.

\section{Small optima}
\label{sec:small-optima}

Pairing auxiliary bins costs a constant even when very few bins
are paired. Also, the leftovers can require two bins at arbitrarily
small area, as witnessed by items of sizes $(1,x)$ and $(x,1)$
for $x>0$. We avoid pairing for small optima by keeping the large
items exactly. For a one-bin optimum we also reserve space for
one of the two long directions before filling the containers.

\begin{lemma}[Partial packings with exact large items]
\label{lem:partial}
Fix a constant $\xi>0$. Given $q\geq1$ and items of total area
at most $q$, we can generate a list of partial packings in $q$
bins in
\[
      2^{O_\xi(q\log(2k))}\,n\log(n+1)
\]
operations and comparisons for $n\geq1$. We may prescribe one additional object
of dimensions in $(0,1]^2$ that must be packed. Suppose that after
deleting a set $F$ of ordinary items the rest fit in $q$ bins
together with the prescribed object, if any. Some packing on the
list leaves ordinary items of total area
\[
                 R\leq 2\area(F)+\xi q.
\]
In this same packing, if every member of $F$ has width at most
$1/4$, the unplaced items of width greater than $1/2$ have area
at most $\xi q$. The analogous statement holds for heights.
The algorithm need not know $F$.
\end{lemma}

\begin{proof}
Let $u_0$ be the least power of two at least
$\max\{16,64/\xi\}$ and take $u=u_0$ in \cref{eq:scales}.
Choose the gap on all ordinary items. Give each ordinary large
item its own labelled slot type of its exact dimensions. There
are at most $q/(\delta a)=O_\xi(q)$ such items. Skip one-side
rounding and all grouping and grid rounding of large items.
In the witness, use the assumed packing of the surviving items
directly, keeping their large slots in place.

Give the prescribed object, if present, a separate label even
if its dimensions fall below the thresholds for large items.
Allow it at most once in a bin and require exactly one occurrence
over the entire tuple of bins. The bound on the number of active
objects becomes $K+1$ and the step bound becomes $k_P+2$.
Allow the prescribed height as an extra summand, at most once,
in every candidate profile level. Likewise, add either zero or
the prescribed width to each candidate endpoint and intersect
the resulting set with $[0,1]$. A predecessor chain can contain
the object only once. Use true ends as release times and omit
the limit $M$ and the slack requirement. This preserves all
labelled slots.

Apply the horizontal and vertical grouping of
\cref{lem:rounded-witness} to the surviving nonmedium items.
Construct both grids on the full ordinary classes and enumerate
the projected types. An ordinary item omitted in the witness
contributes at most twice its original area to the rounded
demand, since at most one side is rounded. The same holds for
omitted fractions. Apply \cref{lem:structured-profile,lem:configuration-dp}
and the whole-item filling rules in the $q$ bins.

For each common guess try every ordered $q$-tuple of layouts
with no repeated labels, enforcing the prescribed label if present.
Use each selected ordinary label for its own item. In the tuple
given by the witness this places all surviving large items.
The medium items cost at most $\eta q$ in original area. Grouping
costs at most $2\eta q$ and the two grids together cost at most
another $2\eta q$ in original area. The profile construction costs at
most $44\eta$ per bin, rounding the raw supplies down costs at
most $\eta$ and the reserves and discretisation in
\cref{lem:configuration-dp} cost at most $7\eta$. These estimates
also hold with the two extra steps, since
$\mu(k_P+2)\leq3\eta$. Summing the positive deficits gives
\[
  R\leq 2\area(F)+\bigl(1+2(2+2)+44+1+7\bigr)\eta q
    =2\area(F)+61\eta q\leq 2\area(F)+\xi q.
\]
If all widths in $F$ are at most $1/4$, none of these items
contributes to a horizontal type wider than $1/2$, since a width
at most doubles. Every unplaced item wider than $1/2$ is medium,
has its own large label or belongs to such a horizontal type.
Thus the same calculation for these items omits the term
$2\area(F)$. The argument for heights uses the vertical types.

For the running time, all thresholds are now constants. Each
bin has room for only $O_\xi(1)$ large slots and horizontal
containers, so first guess the subset of large labels in that
bin. There are $(q+1)^{O_\xi(1)}$ choices. For each subset run
the one-bin program with just these labels, requiring each once.
The number of horizontal and vertical types and all remaining
state bounds are constants depending only on $\xi$. There are
therefore at most $(q+1)^{O_\xi(q)}$ tuples. Filling each and
checking the unplaced items gives the stated bound.
\end{proof}

\begin{lemma}[One optimal bin]
\label{lem:one-optimum}
If $m=1$, a packing into at most two bins can be found in
$O(n\log(n+1))$ operations and comparisons.
\end{lemma}

\begin{proof}
We use the strip removals of \cite[Lemma 6.6]{KarEtAl2026}.
Set $d=1/128$ and $\xi=1/2048$. Put
\[
    T=\{i:h_i>1-d\},\qquad X=\sum_{i\in T}w_i.
\]
The intervals in $T$ are disjoint in an optimal bin, so $X\leq1$.
In both cases below replace a group of items by one prescribed
object and try the list from \cref{lem:partial} with $q=1$.
Omit the object if the group is empty. If only the object remains,
place it directly. We show that for some candidate the leftovers
fit geometrically in the second bin.

\paragraph{Case $X\leq d$.}
Let $W=\{i:w_i>1-d\}$. Every member covers the central interval
$[d,1-d)$, so their total height $Y$ is at most one. Replace
them by a single object of size $(1,Y)$, which can later be
filled by stacking them. For the witness delete all other items
wholly contained in either edge strip of width $d$. This costs
at most $2d$ area. Each remaining interval meets the central
interval. In either edge strip the remaining ordinary items
active at a point were simultaneously active at the adjacent
edge of the central interval, taking the left limit at $1-d$.
Thus widening the stack is feasible.

By \cref{lem:partial}, some candidate has $R\leq4d+\xi<1/16$.
All leftovers have width at most $1-d$. Their items of height
greater than $1-d$ have total width at most $d$, and those of
width greater than $1/2$ have total height at most $2\xi$,
since the deleted items have width at most $d$.

\paragraph{Case $X>d$.}
Replace $T$ by a single object of size $(X,1)$, to be filled
side by side. In the witness delete all other intervals meeting
an interval of $T$. Their load is at most $2d$ everywhere.
Indeed, on $T$ it is at most $d$. At any other point, the
deleted items active there that reach a member of $T$ on the
left all cover a point just inside the nearest such interval.
The corresponding right group has the same bound. Thus the
deleted area is at most $2d$, and each deleted height is at
most $d$. Concatenate the gaps between the intervals of $T$,
including the two exterior gaps, to free width $X$ for the object.

Again $R\leq4d+\xi<1/16$. All leftovers have height at most
$1-d$, and those of height greater than $1/2$ have total width
at most $2\xi$. Moreover, some interval of $T$ meets
$[d/2,1-d/2)$ since $X>d$. Every item of width greater than
$1-d/2$ covers that central interval. Consequently the items
outside $T$ of width greater than $1-d/2$ have total height
at most $d$.

\paragraph{Filling the second bin.}
In the first case set $(s,t)=(d,d)$. In the second case
transpose the leftover rectangles for this geometric packing
only and set $(s,t)=(d,d/2)$. In these coordinates the widths
are at most $1-s$, the items taller than $1-t$ have total
width at most $s$, and those wider than $1/2$ have total
height at most $2\xi\leq t$.

Place the items taller than $1-t$ side by side in a strip of
width $s$. In the remaining width stack the items wider than
$1/2$ in a strip of height $t$. All remaining heights are at
most $1-t$. Place the remaining items taller than $1/2$ side
by side in width at most $2R<1/8$. The free rectangle now has
both sides at least $7/8-d$, and all remaining sides are at
most $1/2$. NFDH succeeds by \cref{obs:shelves}, since
$(7/8-d-1/2)^2>1/16$. Undo any transposition of the entire
layout before reading off the intervals. Try these operations
on every candidate, keeping successful packings only. Skip this
attempt if $A>1$ or a prescribed dimension exceeds one.
\end{proof}

\section{Approximation guarantee and running time}
\label{sec:guarantee}

Without knowing $m$, we take the best packing found by the main run,
the runs for small optima and the trivial algorithm using $n$ bins.

\begin{proof}[Proof of \cref{thm:single-exponential}]
Use the guess from \cref{lem:rounded-witness} and apply
\cref{lem:structured-profile} in its $B$ bins. Next apply
\cref{lem:light-slack} in each bin, losing at most $3\eta B$
in slot and container area. Each deleted large slot costs at
most its area in rounded demand, since it dominated its assigned
item in both coordinates. The surviving large items still have
a compatible assignment. Consider the
raw configuration of each bin, rounding its fractional vertical
widths and small area down to $\mu$-units. This costs at most
$\mu(|S_{\IVer}|+1)\leq\eta$ area per bin. Horizontal container
heights are already multiples of $\mu$. By
\cref{lem:configuration-dp} there is a multiset of $B$ catalogue
entries preserving all these slot counts and losing at most
$7\eta B$ further area in credits. Indeed, $\mu k_P\leq3\eta$,
$\mu(2D+1)\leq\eta$ and $a\leq\eta$ by \cref{eq:scales},
$|S_{\IVer}|\leq 50u^2\lambda$ and $\mu\leq u^{-15}$.
\Cref{lem:block-selection} provides a candidate dominating those totals.

For clarity, let $E$ be the original area of the items and
fractions outside $\IMed$ omitted in \cref{lem:rounded-witness}.
Their rounded demand has area at most $4E$, including the lost
fractions of partially retained items. The surviving assignment
is feasible for the candidate's slots, so the flow can charge
unmatched large items to the original omissions and the slots
deleted for slack.
For the other types sum the positive deficits just proved.
The losses of successive stages add because
$(x-z)_+\leq(x-y)_++(y-z)_+$. Thus the total original area $R$
of items still to be packed satisfies
\[
       R\leq \area(\IMed)+4E+(44+3+1+7)\eta B
          \leq 300\eta m,
\]
where we used $E\leq31\eta m$, $A\leq m$ and $B\leq3m$.
This argument bounds the area of whole unplaced items even
though the structural packing used fractions. If the dominating
candidate had at least $n$ bins, the trivial packing already
satisfies the bound below.

Pool all leftovers, including $\IMed$, and apply
\cref{obs:shelves} once. As $A\leq m$ and $m\geq1$,
the number of bins is at most
\[
   \left\lceil\frac{3m}{2}\right\rceil+1+\eta A+
       \lfloor 4R\rfloor+2
       \leq (3/2+1201\eta)m+4.
\]
Here $\lceil3m/2\rceil\leq3m/2+1/2$. Choose $u$ as the least
power of two at least $4096/\eps$. Then $1201\eta\leq\eps/2$.

\emph{Combining the bounds.}
In addition, try each integer $1\leq q\leq\min\{n,8k\}$ with
$A\leq q$ in \cref{lem:partial}, using $\xi=1/2048$ and no
prescribed object. Complete each candidate by \cref{obs:shelves}.
Also try \cref{lem:one-optimum}. Keep the best complete packing.
For $m\geq8k$ the first bound is at most $(3/2+\eps)m$, since
$4\leq\eps m/2$. For $m\leq8k$ the choice $q=m$ occurs, and
$F=\varnothing$ gives $R\leq m/2048$. The bin count is at most
\[
          m+\lfloor m/512\rfloor+2.
\]
This gives six bins at $m=4$, and $m/512+2\leq m/2$ for $m\geq5$.
Thus we use at most $\lfloor3m/2\rfloor$ bins for $4\leq m\leq8k$
and at most $(3/2+\eps)m$ for all $m\geq4$.

For $m=2,3$ the same bound gives four and five bins, respectively.
\Cref{lem:one-optimum} gives two for $m=1$. Of these three bounds,
the largest excess over $(3/2+\eps)m$ is $1-2\eps$ at $m=2$.

\emph{Arithmetic complexity.}
The gap and grids take $O(n\poly(u))$ operations by
\cref{lem:discretization-rounded-sizes}. For each guess the two
dynamic programs and all their candidate counts are bounded by
$2^{O(u^5\lambda^4)}$. Expanding a candidate with fewer than
$n$ bins takes at most $n$ times the cost of reconstructing one
bin. Grouping and matching large items, scanning the lists, sorting
for NFDH and packing the leftovers take at most
$2^{O(u^5\lambda^4)}n\log(n+1)$ operations even over all candidates
and guesses. The additional runs of \cref{lem:partial,lem:one-optimum}
take $2^{O(k\log(2k))}n\log(n+1)$ operations in total, within
the same bound. Floors used in the construction can be evaluated by
binary search on the indicated integer ranges, including $b\leq n$.
Substituting $u=\Theta(k)$ and $\lambda=\Theta(\log(2k))$ gives
the stated running time.

\emph{Bit complexity.}
For each run on rational input let $Q$ be $1/\mu$ times the product of the
input denominators. Its bit length is $O(N+u\lambda)$. All fixed
grid points, $a$ and $G$ are multiples of $\mu$, and all other
grid points are input dimensions. This follows for the dyadic
endpoints since we stop at $\delta$ and $1/\mu$ is a power of
two. Endpoints, widths, heights and
output starts are multiples of $1/Q$, and areas and assignment
costs are multiples of $1/Q^2$.
The extra dimensions in \cref{lem:one-optimum} are sums of input
dimensions or dyadic constants that are multiples of $\mu$.
The two continuous existence arguments, for pattern widths and
bin multiplicities, require no numerical solutions. Integer counts,
coefficient tuples, path costs and sums over items have polynomial
bit length in $N$ and $u$ by the bounds above. Scaled integer
arithmetic and exact comparisons therefore cost $\poly(N,u)$
bit operations per arithmetic operation. The polynomial in $u$
is absorbed by the exponential factor.
\end{proof}

\begin{remark}[The remaining gap]
A term strictly below $1-2\eps$ for all $m$ would force at
most three bins when $m=2$.
Conversely, a routine guaranteeing three bins in that case would
suffice for $1/2-\eps$ on all inputs by taking the better packing.
Any further decrease would force a single bin whenever $m=1$,
which is NP-hard to decide~\cite{AlbersEtAl2025}.
\end{remark}

\begin{remark}[Linear dependence on the item count with bounded floor]
If taking a floor with result in $[0,n/a]$ and indexing an array
by such an integer take constant time, the factor $n\log(n+1)$
can be replaced by $n$. For the small-item NFDH step round heights
up to multiples of $a/n$. This keeps heights at most $a$, increases
total area by at most $a$ and permits counting sort. The small-area
deficit increases by at most the same amount. Round the heights
of the leftovers up on this grid as well. The unit height is a
grid point, the additional area is at most $a$, and
\cref{obs:shelves} can again use counting sort. The two increases
add at most $8a\leq8\eta m$ to the bin bound, so the same $u$
suffices. The arrays have $O(n/a)$ entries. Using $nQ$
as the common denominator preserves the bit bound of the theorem.
In \cref{lem:partial} choose the constant $u_0$ large enough to
absorb both area increases into $\xi q$, and take the main
parameter $u\geq u_0$ so its floor range suffices. In the second bin
of \cref{lem:one-optimum} use exact dimensions for the strips.
Round up only for the final NFDH call, in the coordinates used
there. The bound $1/2$ is a grid point and the area increase
of at most $a$ fits within the strict area margin.
\end{remark}

\clearpage
\appendix
\section{Proof of the one-side rounding lemma}
\label[appendix]{sec:structural-proof}

Throughout this proof $u\geq16$. We use the main bin and
three kinds of auxiliary bins from the half-compliance argument
of Kar et al.~\cite[Section 2.1]{KarEtAl2026}. To obtain separate
bounds on the two sets of sizes, we detail the treatment of small
heights, cuts at tall items and the joint rounding of exceptional
bins.

\subsection{Rounding with slack and pairing auxiliary bins}

Write $d_0=\log_2(1/\delta)$ and use the set
\[
 Z=\{2^{-j}(1+i/u):1\leq j\leq d_0,\ 0\leq i\leq u,\ i,j\in\Z\}.
\]
It contains $1/4,1/2,3/4,1$ and has at most $(u+1)d_0$ elements,
only $u+1$ of them in $[1/2,1]$. Rounding a side of length at
least $\delta$ up to $Z$ multiplies it by at most $1+\eta$.
In this operation leave shorter sides unchanged.

If a bin has load at most $1-\eta$ everywhere, round heights
in this way. If the occupied intervals fit in a range of length
$1-\eta$, translate its left endpoint to zero and dilate all
starts and widths by $1+\eta$. Shrink the widths to their rounded
values. Both operations are feasible since
$(1+\eta)(1-\eta)\leq1$. We may temporarily enlarge intervals
and at the end shrink every side except the side chosen for
rounding to its original length. We may also reflect a packing,
replacing $[s,e)$ by $[1-e,1-s)$. Loads after reflection
correspond to left limits of the old loads.

Each original bin will give one main bin and one possibly empty
auxiliary bin whose \emph{rounded} contents satisfy one of the
following conditions.
\begin{description}[leftmargin=3.45cm]
\item[Vertical half] All intervals lie in $[0,1/2)$ and load
      is at most one.
\item[Horizontal half] Load is at most $1/2$ everywhere.
\item[Stepped half] Load is at most $1/4$ on $[0,1/2)$ and
      at most $3/4$ on $[1/2,1)$.
\end{description}
Two vertical halves fit side by side, two horizontal halves can
be superposed and two stepped halves can be superposed after
reflecting one (\cref{fig:halves}). If the three counts are $m_1,m_2,m_3$, their sum
is $m$. There are at most three odd counts, and at most two
when $m$ is even. Thus the total number of bins is at most
\[
     m+\sum_{j=1}^3\lceil m_j/2\rceil
          \leq\lceil 3m/2\rceil+1.
\]

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.94cm,y=0.66cm,font=\small]
  \foreach \offset in {0,5.7,11.4}{
    \fill[orange!22] (\offset,0) rectangle +(4,4);
  }
  \fill[inkblue!21] (0,0) rectangle (2,4);
  \fill[inkblue!21] (5.7,0) rectangle (9.7,2);
  \fill[inkblue!21] (11.4,0) -- (11.4,1) -- (13.4,1) --
    (13.4,3) -- (15.4,3) -- (15.4,0) -- cycle;
  \draw[inkblue,thick] (2,0) -- (2,4) (5.7,2) -- (9.7,2)
    (11.4,1) -- (13.4,1) -- (13.4,3) -- (15.4,3);
  \foreach \offset in {0,5.7,11.4}{
    \draw (\offset,0) rectangle +(4,4);
  }
  \node[below] at (2,0) {Vertical halves};
  \node[below] at (7.7,0) {Horizontal halves};
  \node[below] at (13.4,0) {Stepped halves};
  \node[above] at (2,4) {$1/2$};
  \node[left] at (5.7,2) {$1/2$};
  \node[above] at (13.4,4) {$1/2$};
  \node[left] at (11.4,1) {$1/4$};
  \node[right] at (15.4,3) {$3/4$};
\end{tikzpicture}
\caption{Pairing two auxiliary bins of the same kind. The two
colours indicate the capacity available to each packing. For
stepped halves, reflecting one packing in time exchanges the
two half-intervals and makes the load bounds add up to one.}
\label{fig:halves}
\end{figure}

\subsection{Clearing small loads and selecting disjoint intervals}

Work in a single bin. For a set $F$ of items write
$h(F)=\sum_{i\in F}h_i$. Delete items wholly contained in
$[0,\eta)$ or $[1-\eta,1)$, at cost at most $2\eta$ in area.
Extend every remaining interval starting before $\eta$ to start
at zero, and every one ending after $1-\eta$ to end at one.
All intervals meeting the left strip already cover $\eta$,
and those meeting the right strip already cover a point just
before $1-\eta$. These extensions preserve feasibility. We use
the extended intervals for the rest of this proof.

Call an item low if $h_i\leq\eta$ and let $f$ be the load of all
low items. Choose an inclusion-minimal subset of the low items
whose load is at least $\min\{f(x),\eta\}$ at every $x$. Such
a subset exists by finiteness. For each selected item $i$ there
is a point $x_i$ in its interval at which removing it would
violate the requirement. The selected load at $x_i$ is therefore
less than $2\eta$. At any $x$, divide the selected items active
there according to whether $x_i\leq x$ or $x_i>x$. All items in
the first group cover its largest witness point and all in the
second cover its smallest witness point, whenever the respective
groups are nonempty. The selected load is less than $4\eta$
everywhere. Delete the selected items at cost at most $4\eta$.
At any point still covered by a low item the original low load
there exceeded $\eta$, so the remaining load is at most $1-\eta$.
This property persists under further removals. In particular,
if we now remove a family of items, the load is at most $1-\eta$
at every point covered by that family. Either a removed item there
had height greater than $\eta$ or a low item covered the point
before the removal.

Call a point critical if its current load exceeds $1-\eta$.
Removing any seed item for the auxiliary bin leaves no critical
point on its interval. This follows from the preceding property
for a low seed and from the height removed otherwise. To extend
the selection to the right, take the first critical point at or
after the seed's end. Some item starts there, since immediately
to its left there is slack. Remove one such item. Its height
exceeds $\eta$, so there is now slack throughout its interval.
Continue until no critical point to the right remains. The
selected intervals are disjoint. The same procedure works to
the left by reflection, and a sweep from zero works without a
seed. With a seed and both extensions, or with a complete sweep,
the main bin admits height rounding. One extension suffices if
the seed reaches the opposite edge.

\subsection{Items meeting an edge and crossing the midpoint}

Consider the two families
\[
  \mathcal A=\{i:s_i=0,\ e_i>1/2\},\qquad
  \mathcal B=\{i:s_i<1/2,\ e_i=1\}.
\]
We give the cases up to reflection. Whenever a case supplies
height or width slack in the main bin, apply the corresponding
rounding operation above.

\paragraph{An empty family or a full-width item.}
If $\mathcal A$ is empty, move every item starting at zero to
a vertical half, rounding its width to $1/2$. These items shared
a start, and all remaining starts are at least $\eta$.
If an item belongs to both families it has width one. For height
at most $1/2$ take it alone in a horizontal half at height $1/2$.
For height greater than $1-\eta$, discard everything else at area
cost at most $\eta$ and keep it at width one. In the remaining
case sweep from zero without selecting this item. At zero, if
critical, there is another item starting there, and at later
points the full-width item cannot start again. All selected
heights are at most $1/2$. Round them to $1/2$ in a horizontal half.

\paragraph{Disjoint nonempty families.}
Suppose some $i\in\mathcal A$ has height at most $1/4$. If some
$j\in\mathcal B$ does too, move both into a horizontal half at
width one. Their old intervals cover the bin, leaving height
slack throughout. Otherwise use $i$ as a seed and extend right.
Each successor starts after the midpoint and meets an item of
$\mathcal B$ of height greater than $1/4$. Round the seed height
to $1/4$ and the successors to $3/4$, giving a stepped half.
We can now assume every member of either family has height
greater than $1/4$. If $h(\mathcal A)\geq1/2$, use any member
of $\mathcal B$ as seed and extend left. The seed and each
predecessor meet all of $\mathcal A$ simultaneously along their
respective intervals. Each has height at most $1/2$, giving a
horizontal half by rounding heights to $1/2$.

Thus in the remaining case each family consists of one item,
which we denote by
\[
     L=[0,\ell),\qquad R=[b,1),\qquad
     0<b<1/2<\ell<1,\qquad
     \alpha=h_L,\quad\beta=h_R,\quad
     1/4<\alpha,\beta<1/2.
\]
Every other item has height at most $3/4$ since $L,R$ cover
the bin. Items of height greater than $1/2$, called tall, are
pairwise disjoint and avoid $[b,\ell)$ since $\alpha+\beta>1/2$.
If their total width in $[0,b)$ is at most $2\eta$, discard
those on that side and extend left from $R$. Rounding all
selected heights to $1/2$ gives a horizontal half. Henceforth
the tall items in each of $[0,b)$ and $[\ell,1)$ have total
width greater than $2\eta$.

\subsection{Cuts on both sides of the overlap}

A left cut is an endpoint $x$ of a tall item with
$\eta\leq x\leq b-\eta$. A right cut is such an endpoint $y$
with $\ell+\eta\leq y\leq1-\eta$. An item \emph{strictly
crosses} $x$ if $s_i<x<e_i$. The sum of heights of the strict
crossers at a cut is less than $1/2$, by considering a point
sufficiently close to the cut on the side occupied by the
incident tall item. In particular, besides $L$ at $x$ or $R$
at $y$ the strict crossers have total height less than $1/4$.

Suppose both cuts exist and fix one of each. We will use the
following way to fill a vertical half. Given two groups, each of
total height at most $3/4$, with widths at most $1/2$ and total
height at most $1/4$ among members wider than $1/4$, increase
the wider intervals to width $1/2$. Increase the others to
width $1/4$ and put the two groups' shorter intervals in opposite
quarters. In either quarter we use at most $3/4$ from one group
and $1/4$ from the other.

Define the two edge groups
\[
  U=\{i:s_i=0\}\setminus\{L\},\qquad
  V=\{i:e_i=1\}\setminus\{R\}.
\]

\paragraph{Both cuts near the edges.}
If $x\leq1/4$ and $y\geq3/4$, each edge group has the stated
bounds. For example, $U$ shares zero
with $L$, its widths are at most $1/2$ by uniqueness of $L$,
and its wider members strictly cross $x$. Move $U,V$ to a vertical
half. Keep $L$ fixed and shift all other remaining intervals
starting before $\ell$ left by $\eta$. These starts were at
least $\eta$. Shifted intervals already met $L$ and cannot newly
meet any unshifted interval starting at or after $\ell$.
Consequently no disjoint pair becomes intersecting. Any finite
family of pairwise intersecting intervals has a common point,
as the latest start is before the earliest end, so the load is
feasible. The item $R$ moved left and all other remaining items
already ended by $1-\eta$. This gives width slack.

\paragraph{One cut near an edge.}
Suppose $x\leq1/4$ and $y<3/4$, or reflect the other mixed case.
Delete items wholly in $[\ell,\ell+\eta)$ at area cost at most
$\eta$. Move $U$ and the remaining items starting in
$[\ell,\ell+\eta)$ to a vertical half. The latter group shares
a point just before $\ell+\eta$ with $R$ and has widths less
than $1/2$. Members wider than $1/4$ strictly cross $y$ since
they start before $\ell+\eta\leq y$ and end after $\ell+1/4$.
Thus the group bounds hold. Move $L$ right by $\eta$. All
other remaining intervals active on its added part were active
just before $\ell$, so this is feasible. All starts are now at
least $\eta$.

\paragraph{Both cuts near the midpoint.}
Let $x>1/4$ and $y<3/4$. We have $2\eta<y-x<1/2$. Define
\[
    F=\{i:s_i<x,\ e_i>y-\eta\}
        \ \cup\ \{i:s_i<x+\eta,\ e_i>y\}.
\]
These items strictly cross $x$ or $y$ and are distinct from
$L,R$, so each has height less than $1/4$. If some member has
width greater than $1/2$, use it as seed and extend both ways.
Place the disjoint selected intervals consecutively, seed first.
Their lengths sum to at most one. Round the seed height to $1/4$
and all others to $3/4$, giving a stepped half.

Otherwise delete items wholly in $[x,x+\eta)$ or $[y-\eta,y)$
at cost at most $2\eta$. Move $F$ and every remaining interval
contained in $[x,y)$ to a vertical half. Put all of $F$ at zero
with widths rounded to $1/2$. Translate the contained intervals
by $-x$. To check the load, consider their old positions. On
$[x+\eta,y-\eta)$ all of $F$ was present together with at least
one of $L,R$. Thus the load of $F$ and the contained intervals
was at most $3/4$ there. In the left edge strip, the surviving
contained intervals active at any point are a subset of those
active at $x+\eta$. In the right edge strip use the left limit
at $y-\eta$. The same bound follows throughout, including where
only $F$ remains after translation. Hence the contained intervals
can have their heights rounded up using $Z$.

Each interval left in the main bin now either starts before $x$
and ends by $y-\eta$, or starts at or after $x+\eta$ and ends
after $y$. Shift the second family left by $\eta$. The two
families can meet only on $[x,y-\eta)$. There, active members
of the first family strictly crossed $x$, and active members of
the second strictly crossed $y$ before the shift. Their two
loads sum to at most one. The main bin now ends by $1-\eta$.

\subsection{When a cut is missing}

By reflection suppose there is no left cut. Since the tall
intervals on the left have total width greater than $2\eta$,
one meets the interior of $[\eta,b-\eta]$. Neither endpoint
lies in that closed interval. Our initial extensions imply that
this tall item is
\[
             T=[0,t),\qquad b-\eta<t\leq b.
\]
Delete items wholly in $[t,b)$ at cost at most $\eta$. Put
\[
        g=1-\alpha-h_T,\qquad
        F=\{i\ne L,T:s_i<t,\ e_i>b\}.
\]
We have $0\leq g<1/4$ and $h(F)\leq g$ by looking just before $t$.

\paragraph{Spare capacity beside the tall item.}
If $h(F)\leq g-\eta$, move $R$ and all items other than $T$
ending by $b$ into a horizontal half at their old positions.
The latter items use at most $g$ before $t$, beside $L,T$.
Those active between $t$ and $b$ were also present just before
$t$, by the deletion in the gap. Round their heights using $Z$,
and round the disjoint $R$ to height $1/2$. This gives the
required half since $(1+\eta)g<1/2$. Before $t$ the remaining
load is bounded by $\alpha+h_T+h(F)\leq1-\eta$. In $[t,b)$
all remaining active items cover $b$, where $R$ was present,
and from $b$ onward removing $R$ suffices. Round main bin heights.

\paragraph{Little spare capacity.}
Suppose $h(F)>g-\eta$. The load just before $t$ exceeds
$1-\eta$, so no low item is active there. No item other than
$T$ starting before $t$ can end in $[t,b]$, as its height would
be at most $g-h(F)<\eta$. In particular, every item active in
$[t,b)$ covers $b$. There are two possibilities.
\begin{itemize}
\item If $F$ is empty, then $g<\eta$. Only $L,T$ occur on
      $[0,t)$, since their joint load exceeds $1-\eta$ there
      and any additional item would be low. Call this a
      \emph{tight} bin.
\item Otherwise take any $J\in F$ as a seed and extend left.
      The seed and each predecessor meet $L,T$ before $t$ and
      have heights at most $g$. If $e_J\geq1/2$, extend right
      as well. Round the left selection including $J$ to height
      $1/4$ and the right successors to $3/4$. This is a stepped
      half, and the main bin has height slack everywhere.
      This finishes the case $e_J\geq1/2$.
      If $e_J<1/2$, the left selection including $J$ fits in
      the first half at height $1/4$ and leaves slack at least
      $\eta$ throughout $[0,t)$.
\end{itemize}
In the two unfinished cases take the left selection just described
(empty in a tight bin) and add all items ending at one other
than $R$. Give these latter items width $1/2$ in $[1/2,1)$.
They have total height at most $1-\beta<3/4$ and widths at most
$1/2$ by uniqueness of $R$. This gives a stepped half. We call
the main bins in these two cases \emph{exceptional}.

\paragraph{Rounding ordinary intervals in exceptional bins.}
Keep $T$ on $[0,t)$ and extend $R$ to $[t,1)$. All other
remaining intervals, including $L$, ended by $1-\eta$.
Dilate just these ordinary intervals from zero by $1+\eta$
and reduce their widths to the ceilings in $Z$ as before.
In a nontight bin round the height of $T$ up using $Z$.
For now leave its height unchanged in a tight bin. Throughout
this step $T$ and $R$ keep their respective intervals $[0,t)$ and
$[t,1)$. We transfer items between bins only after verifying
feasibility for these intervals.

To verify feasibility at $x$, put $p=x/(1+\eta)$. The ordinary
intervals now active were all active at $p$ before dilation.
If $x<t$, the slack in a nontight bin covers the increase in
$h_T$, which is at most $\eta$. In a tight bin only $L$ can
accompany $T$. If $p<t\leq x$, the new load of $R$ replaces
the larger old load of $T$. If $t\leq p<b$, all the ordinary
intervals in question also covered $b$ together with $R$.
For $p\geq b$ the old load at $p$ already included $R$.
This proves the claim in all cases.

\subsection{Joint rounding across exceptional bins}

We finish by changing the assignments of $L$ and $T$ across
bins. We use the following elementary grouping operation.
Given $s$ slots with one scalar capacity each and one item
per slot of that size, keep all values if $s<u$. Otherwise
sort by decreasing capacity and form consecutive blocks of
size $\lceil s/u\rceil$, allowing a shorter last block.
Discard the first block's items. Round each later block's
items up to its largest size and assign them injectively to
the preceding block's slots. Each assigned item fits, at most
$u$ sizes occur, and at most $2\eta s$ items are discarded.
An unfilled slot can be treated as having new load zero.

First group the tight bins by the rounded width of $L$. There
are at most $u+1$ groups since this width exceeds $1/2$.
Within each group apply the operation to the heights of $L$,
keeping the common width and start zero. This does not increase
any slot's load. Write $\alpha'$ for the new height in a slot,
or zero if it is empty. Increase the height of its $T$ to
$1-\alpha'$. On $[0,t)$ the only possible companion was $L$,
whose rounded width exceeds $t$, so the increase is feasible.
It is an increase since $\alpha'\leq\alpha$ and
$\alpha+h_T\leq1$. This first grouping leaves at most
$u(u+1)+1$ different tall heights in tight bins.

All exceptional bins together now have at most
$u(u+1)+1+(u+1)\leq2u^2$ distinct heights of $T$, including
those rounded using $Z$. Group them by this height. Within each
group apply the same operation to the widths of $T$, keeping
start zero. In a slot with old width $t$ let $t'\leq t$ be
the new width, using $t'=0$ in a vacant slot. Extend $R$ to
$[t',1)$. On $[t',t)$ it replaces a taller item, so this is
feasible. Thus $R$ has width $1-t'$, also when $t'=0$.
Undoing a reflection preserves all sizes.

\pagebreak[3]
\paragraph{Accounting.}
Preprocessing costs at most $6\eta$ per original bin and the
local cases cost at most $2\eta$ more. Each of the two grouping
operations discards at most $2\eta m$ items of area at most one.
The omitted area is therefore at most
\[
   (6+2+2+2)\eta m=12\eta m\leq13\eta m.
\]
To count widths and heights separately, designate $L,T,R$ in
the exceptional bins as width-rounded whenever retained. The
width of $L$ belongs to $Z$, and the grouped widths of $T$
and their complements give at most $4u^3+1$ additional values,
including one for a vacant slot. All other large items have
a rounded side in $Z$. Thus the number of designated widths
is at most
\[
      (u+1)d_0+4u^3+1\leq32u^3,
\]
since $d_0\leq15u\lambda$ and $\lambda\leq u$. Only values
in $Z\cap[a,1]$ are needed as designated heights. There are
at most $(u+1)\log_2(1/a)\leq8u\lambda$ of these. Restore
all undesignated sides to their original sizes and pair the
auxiliary bins as above. This proves \cref{lem:one-side}.
\hfill$\square$

\section*{Declaration of Generative AI Use}

The authors used OpenAI's Codex to develop the improved algorithm
and its proofs. They also used Codex to check the rounding arguments
and the running time of the dynamic programs and to draft and revise
the text and \LaTeX{} source.


\end{document}